%% file: main.tex
\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Ann}{\operatorname{Ann}}

\newcommand{\Aut}{\operatorname{Aut}}

\begin{document}

\hypersetup{pdftitle={Cardy's crossing probability is transcendental at every rectangle with rational squared aspect ratio except the square, and the arithmetic of other SLE and annulus crossing probabilities},pdfauthor={Shawn Krisman}}
\title[Transcendence of crossing probabilities]{Cardy's crossing probability is transcendental at every rectangle
with rational squared aspect ratio except the square, and the arithmetic of other SLE and annulus crossing
probabilities}

\author{Shawn Krisman}


\begin{abstract}
Let $\pi_h(r)$ be Cardy's crossing probability for critical planar percolation in a rectangle of aspect ratio $r$.
We prove that $\pi_h(r)$ is transcendental for every $r>0$ with $r^2\in\QQ$ and $r\ne1$, while $\pi_h(1)=1/2$.
The integral $I_\eta(1/3,1/3)$ that gives $\pi_h$ is an elliptic logarithm over a torsion logarithm on the CM curve
$y^2=x^3+16$, with $\eta=\lambda(ir)$ algebraic, so by Schneider's theorem it is rational, exactly when an explicit
point $P(\eta)$ is torsion, or transcendental. When $r^2\in\QQ$, $\theta=\eta(1-\eta)$ lies in a ring class field of
$\QQ(\sqrt{-pq})$, which is generalized dihedral over $\QQ$; if $P(\eta)$ were torsion, $\theta$ would also generate a
ray class field of $\QQ(\sqrt{-3})$. Comparing the two bounds the torsion order, and a finite exact computation leaves
only $r=1$. The hypothesis cannot be weakened to ``$\eta$ algebraic'', and $\pi_h(\sqrt2)+\pi_h(2)=1/2$ relates two
transcendental values. The method applies to other SLE observables. We classify Schramm's left passage probability at
real algebraic slopes for every $\kappa$ of genus at most one; for $\kappa=6$ it is transcendental at nonzero rational
slopes, and for $\kappa=16/3$ whenever the squared slope is a positive rational, which also makes the SLE$_{16/3}$
boundary hitting probability transcendental at rational points. The covariance of horizontal and vertical crossings in
Watts' formula is a difference of archimedean local heights. The annulus crossing probabilities of Sun, Xu and Zhuang,
eta quotients of weight zero, behave the other way: algebraic at CM moduli, transcendental at algebraic radius ratios.
\end{abstract}

\maketitle

\input{s1_intro}
\input{s2_curve}
\input{s3_schneider}
\input{s4_cft}
\input{s5_finite}
\input{s6_examples}
\input{s_sle}
\input{s_annulus}
\appendix
\input{s7_computation}

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}

%% file: s1_intro.tex
\section{Introduction}\label{sec:intro}

\subsection{Cardy's formula}
Consider critical planar percolation in a rectangle of width $r$ and height $1$, and let $\pi_h(r)$ be the scaling
limit of the probability that an open cluster joins the two vertical sides. Cardy's formula \cite{Car92} predicts
\begin{equation}\label{eq:cardy}
\begin{aligned}
  \pi_h(r)&=\frac{3\Gamma(2/3)}{\Gamma(1/3)^2}\,\eta^{1/3}\,{}_2F_1\!\left(\tfrac13,\tfrac23;\tfrac43;\eta\right)\\
  &=\frac{1}{B(\frac13,\frac13)}\int_0^\eta s^{-2/3}(1-s)^{-2/3}\,ds=I_\eta\!\left(\tfrac13,\tfrac13\right),
\end{aligned}
\end{equation}
where $\eta=\lambda(ir)$ and $\lambda=\vartheta_2^4/\vartheta_3^4$ is the modular lambda function, with nome
$e^{\pi i\tau}=e^{-\pi r}$ at $\tau=ir$. For site percolation on the triangular lattice, Smirnov proved the formula
\cite{Smi01}. We use the conventions of Kleban and Zagier \cite{KZ03}: their eq.~(1) is
$\pi_h(r)+\pi_h(1/r)=1$; their eq.~(3) is \eqref{eq:cardy} with the constant written as
$2\pi\sqrt3/\Gamma(1/3)^3$, which equals $3\Gamma(2/3)/\Gamma(1/3)^2$ by the reflection formula; their eq.~(12)
gives $\eta=\lambda(ir)$; and their eq.~(20) writes $\pi_h(r)$ as an Eichler integral of $\eta(\tau)^4$.
(We read Cardy's paper and Smirnov's only as quoted in \cite{KZ03}.) In particular $\pi_h(1)=1/2$. If $r^2\in\QQ$,
then $ir$ is a CM point, so $\eta=\lambda(ir)$ is an algebraic number.

\subsection{Results}
\begin{theorem}\label{thm:main}
Let $r>0$ with $r^2\in\QQ$. If $r\ne1$, then $\pi_h(r)$ is transcendental.
\end{theorem}

The proof has two parts. The first applies to any algebraic $\eta$.

\begin{theorem}\label{thm:A}
Let $E:y^2=x^3+16$ and, for $\eta\in(0,1)$, let $P(\eta)=\bigl(-4(\eta(1-\eta))^{1/3},\,8\eta-4\bigr)\in E(\RR)$,
with the real cube root. If $\eta$ is algebraic, then $I_\eta(1/3,1/3)$ is either rational or transcendental. It is
rational if and only if $P(\eta)$ is a torsion point.
\end{theorem}

Theorem~\ref{thm:A} follows quickly from a theorem of Schneider \cite{Sch37} once the integral \eqref{eq:cardy} is
recognised as an elliptic logarithm on a curve with complex multiplication (Section~\ref{sec:curve}). The $j=0$
structure of Cardy-type formulas is well known to physicists; Maier \cite{Mai03}, for instance, writes several crossing
formulas in terms of an equianharmonic elliptic function. So we regard Theorem~\ref{thm:A} as close to folklore,
although we have not found it stated. The new content is the uniform statement, Theorem~\ref{thm:main}, which needs a
proof that $P(\lambda(ir))$ is never torsion for $r\ne1$.

The hypothesis $r^2\in\QQ$ cannot be weakened to ``$\eta$ algebraic''. Torsion points of $E$ produce real algebraic
$\eta\in(0,1)$ with
\[
  I_\eta(1/3,1/3)\in\{\tfrac12,\tfrac14,\tfrac27,\tfrac17,\tfrac37,\tfrac2{13},\tfrac5{13}\}
\]
(Table~\ref{tab:finite}). Only the first of these comes from a rectangle with $r^2\in\QQ$. The proof must therefore use
the CM point $ir$, and it does so through class field theory (Section~\ref{sec:cft}).

\begin{remark}\label{rem:relation}
The values are not $\QQ$-linearly independent:
\[
  \pi_h(\sqrt2)+\pi_h(2)=\tfrac12 .
\]
Both values are transcendental, and the sum of the two points is the $6$-torsion point $(4\sqrt[3]2,12)$; see
Proposition~\ref{prop:relation}. Since $\pi_h(1/r)=1-\pi_h(r)$, we restrict to $r\ge1$. A numerical search over
$r^2=p/q\ge1$ with $p,q\le30$, at $45$ digits, found no other relation $a\pi_h(r_1)+b\pi_h(r_2)\in\QQ$ with coprime
$|a|,|b|\le3$ and rational value of denominator at most $144$ (Section~\ref{sec:examples}). This is numerical
evidence only.
\end{remark}

Section~\ref{sec:sle} applies the same method to other SLE observables: Schramm's left passage probability, whose
values at algebraic slopes we classify for every $\kappa$ of genus at most one (Theorem~\ref{thm:left}), the
boundary hitting probability of SLE$_{16/3}$, and Watts' formula (there the companion value $N_h(1)$ rests on a
prediction of Cardy, not on a theorem). Section~\ref{sec:annulus} treats the annulus crossing probabilities of Sun,
Xu and Zhuang, which are modular functions and behave in the opposite way. The formulas of Sun, Xu and Zhuang are
taken from an unrefereed preprint \cite{SXZ24}: our statements there are proved for the eta quotients, and for the
percolation probabilities conditionally on \cite{SXZ24}.

\subsection{Prior work}
Kleban and Zagier \cite{KZ03} and Diamantis and Kleban \cite{DK09} study the modular properties of Cardy's and related
crossing functions, and Maier \cite{Mai03} their elliptic-function structure. We found no arithmetic result on their
values. A search of arXiv, GitHub, Zenodo and the Hexagon preprint server (December 2026) found no prior claim of
transcendence or irrationality for Cardy's or Watts' crossing probabilities. For the general theory of transcendence
of periods and elliptic integrals we refer to Waldschmidt's survey \cite{Wal08} and to Huber and W\"ustholz
\cite{HW22}.

\subsection{Method}
Write $\theta=\eta(1-\eta)$, so that $j(ir)=256(1-\theta)^3/\theta^2$. Two Galois structures meet.
\begin{itemize}
\item If $r^2=p/q$, then $\theta$ is the value at a CM point of a Hauptmodul for $\Gamma_0(2)$, so it lies in a ring
  class field of $K'=\QQ(\sqrt{-pq})$ (Proposition~\ref{prop:U1}). Such a field has generalized dihedral Galois group
  over $\QQ$. The function $\lambda$ itself would only give a ray class field, which is not dihedral, so the passage
  from $\eta$ to $\theta$ matters.
\item If $P(\eta)$ is torsion with annihilator $\fn$ in $\cO=\ZZ[\zeta_3]$, then $\theta$ is a Weber function value,
  and $K(\theta)$ is the ray class field of $K=\QQ(\sqrt{-3})$ modulo $\fn$ (Proposition~\ref{prop:U2}).
\end{itemize}
A short group-theoretic argument shows that $(\cO/\fn)^\times/\mu_6$ must have exponent at most $2$ (if $K'\ne K$),
or that complex conjugation must act on it by inversion (if $K'=K$). This bounds $\fn$, and a finite computation
finishes the proof (Section~\ref{sec:finite}).

\subsection{Conventions}
Results that rest on computer calculations are stated with the script that certifies them
(Appendix~\ref{sec:computation}). Three standard facts are quoted from textbooks without re-checking the page in
question for this paper: the main theorem of complex multiplication for ray class fields \cite[Ch.~II,
Thm.~5.6]{Sil94}, the generalized dihedral structure of ring class fields \cite[\S9]{Cox89}, and the moduli
interpretation of $Y_0(2)$ over $\QQ$ \cite[Ch.~7]{DS05}. Sections~\ref{sec:sle}--\ref{sec:annulus} add two more:
the characterisation of local heights \cite[Thm.~VI.1.1]{Sil94} and \cite[Prop.~6.34]{Law05}. Theorem numbers in
\cite{Dub03,Dub06,Mai03,RS05} are those of the arXiv versions. Throughout, $(\cO/\fn)^\times/\mu_6$ denotes the quotient
of $(\cO/\fn)^\times$ by the image of $\mu_6$; the map $\mu_6\to(\cO/\fn)^\times$ is injective unless $\fn\mid2$ or
$\fn\mid\sqrt{-3}$.

%% file: s2_curve.tex
\section{The elliptic curve}\label{sec:curve}

Let $w^3=s(1-s)$. This plane curve has genus one, and the integrand of \eqref{eq:cardy} is the holomorphic differential
$s^{-2/3}(1-s)^{-2/3}ds=ds/w^2$. Put
\[
  x=-4w,\qquad y=8s-4 .
\]
Then $y^2=16-64s(1-s)=16-64w^3=x^3+16$, so we are on
\[
  E:\ y^2=x^3+16 ,
\]
a curve with $j=0$ (Cremona's curve $27a$). Its endomorphism ring is $\cO=\ZZ[\omega]$, $\omega=e^{2\pi i/3}$, acting
by $[\omega](x,y)=(\omega x,y)$, and its CM field is $K=\QQ(\sqrt{-3})$. The rational torsion is $\ZZ/3$, generated by
$Q_1=(0,4)$; put $Q_0=-Q_1=(0,-4)$. For $s\in[0,1]$, the point
\[
  P(\eta)=\bigl(-4\,\theta^{1/3},\ 8\eta-4\bigr),\qquad \theta=\eta(1-\eta)\in(0,\tfrac14],
\]
with the real cube root, traces a path on $E(\RR)$ from $P(0)=Q_0$ to $P(1)=Q_1$.

\begin{proposition}\label{prop:ellog}
Let $\Lambda$ be the period lattice of $\omega_E=dx/(2y)$, and let $L(\eta)=\int\omega_E$ along the image of the real
path $s\in[0,\eta]$. Then:
\begin{enumerate}
\item $\int_0^\eta s^{-2/3}(1-s)^{-2/3}ds=6L(\eta)$. Hence $B(\frac13,\frac13)=6L(1)$ and
  $I_\eta(\frac13,\frac13)=L(\eta)/L(1)$.
\item $L(\eta)\equiv u(P(\eta))-u(Q_0)\pmod\Lambda$, where $u$ is any elliptic logarithm.
\item $L(1)\equiv u(Q_0)\pmod\Lambda$. So $L(1)$ is a positive real number with $L(1)\notin\Lambda$ and
  $3L(1)\in\Lambda$.
\item The Weierstrass model attached to $\Lambda$ is $(X,Y)=(x,2y)$, $Y^2=4X^3+64$, so $g_2=0$ and $g_3=-64$, and
  $\wp_\Lambda(z)$ is the $x$-coordinate of the point with logarithm $z$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Differentiating $w^3=s(1-s)$ gives $dw=(1-2s)\,ds/(3w^2)$. So
$dx/(2y)=-4dw/(2(8s-4))=ds/(6w^2)$. The integrand is positive, and $dx/(2y)$ is holomorphic on $E$, including at
$s=\frac12$, where $y=0$.
(2) This is the definition of the elliptic logarithm along a path.
(3) $Q_1-Q_0=-2Q_0=Q_0$, because $3Q_0=0$; and $Q_0\ne0$.
(4) Substitute into $y^2=x^3+16$.
\end{proof}

\begin{remark}
The integrand is also often written as a differential on $y^3=s^2(1-s)^2$. That is the same curve: put
$y=s(1-s)/w$. Numerically, PARI's \texttt{ellpointtoz} confirms that
$(z(P)-z(Q_0))-I_\eta(\frac13,\frac13)\,(z(Q_1)-z(Q_0))\in\Lambda$ to $10^{-78}$ at $r=1,\sqrt2,2,\sqrt3,3/2,\sqrt{7/3}$
(script \texttt{ellcheck.gp}).
\end{remark}

Since $\lambda(i/r)=1-\lambda(ir)$, we have $\theta(i/r)=\theta(ir)$ and $P(1-\eta)=-P(\eta)$. So the symmetry
$\pi_h(1/r)=1-\pi_h(r)$ corresponds to $P\mapsto-P$. The control case is $r=1$: there $\eta=\frac12$ and
$P(\frac12)=(-\sqrt[3]{16},0)$ is a point of order $2$, so $P-Q_0$ has order $6$ and $\pi_h(1)=\frac12$.

%% file: s3_schneider.tex
\section{The dichotomy at a single point}\label{sec:schneider}

We use the following theorem of Schneider \cite[Satz~II and Satz~IIa, pp.~3--4]{Sch37}. The statement below is our
paraphrase of the German original.

\begin{theorem}[Schneider 1937]\label{thm:schneider}
Let $\wp(x)$ and $\wp^*(qx)$ be Weierstrass functions that are algebraically independent as functions of $x$, and
suppose that neither has a pole at $x=\beta$. Then at least one of the seven numbers
$g_2,g_3,g_2^*,g_3^*,\wp(\beta),\wp^*(q\beta),q$ is transcendental. In particular (Satz~IIa, which keeps the
hypothesis that $\wp(x)$ and $\wp^*(qx)$ are algebraically independent), if the invariants are algebraic and
$\wp(\beta)$, $\wp^*(\beta^*)$ are both algebraic, then $q=\beta^*/\beta$ is transcendental.
\end{theorem}

Schneider remarks (p.~4) that $\wp(x)$ and $\wp^*(qx)$ are algebraically dependent exactly when the period lattice of
$\wp^*$, divided by $q$, is commensurable with that of $\wp$. For $\wp^*=\wp$ with CM field $k$ (or $k=\QQ$ without
CM), this happens if and only if $q\in k$. So we obtain:

\begin{corollary}\label{cor:schneider}
Let $\wp$ have algebraic invariants and CM field $k$. If $u,u'\notin\Lambda$, the numbers $\wp(u)$ and $\wp(u')$ are
algebraic, and $u'/u$ is algebraic, then $u'/u\in k$.
\end{corollary}

Waldschmidt \cite[Thm.~20]{Wal08} records the same theorem and draws the consequence we need: an elliptic integral of
the first kind between algebraic points, divided by a nonzero period, is either in the field of endomorphisms or
transcendental. (Below we divide by $L(1)$, a third of the nonzero period $3L(1)\in\Lambda$; this changes nothing.)
The statement also follows from the Schneider--Lang criterion, and from the later linear independence
theorems of Masser and W\"ustholz surveyed in \cite{Wal08} and \cite{HW22}.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $\eta\in(0,1)$ be algebraic, and suppose that $\alpha=I_\eta(\frac13,\frac13)$ is algebraic. Then $\alpha>0$.
\begin{enumerate}
\item Put $u=L(\eta)$ and $u'=L(1)$, using the model of Proposition~\ref{prop:ellog}(4). Here $u\notin\Lambda$,
  since otherwise $P(\eta)=Q_0$, which is impossible because $x(P(\eta))\ne0$. Also $u'\notin\Lambda$ by
  Proposition~\ref{prop:ellog}(3).
\item $\wp(u)=x(P(\eta)-Q_0)$ and $\wp(u')=x(Q_0)=0$ are algebraic.
\item $u'/u=1/\alpha$ is algebraic, so $1/\alpha\in K=\QQ(\sqrt{-3})$ by Corollary~\ref{cor:schneider}. Since
  $\alpha$ is real, $\alpha\in K\cap\RR=\QQ$.
\end{enumerate}
Now write $\alpha=a/b$ in lowest terms. Then $bL(\eta)=aL(1)$ holds exactly, as real numbers. Hence
$b(P(\eta)-Q_0)=aQ_0$ in $E$, so $3bP(\eta)=0$ and $P(\eta)$ is torsion.

Conversely, suppose $P(\eta)$ is torsion, of order $n$. Then $L(\eta)\in\frac1{3n}\Lambda\cap\RR$ and
$L(1)\in\frac13\Lambda\cap\RR$. Both are nonzero elements of the discrete group $\frac1{3n}(\Lambda\cap\RR)$, which
has rank one, so their ratio is rational.
\end{proof}

\begin{corollary}\label{cor:Aprime}
If $r>0$ and $r^2\in\QQ$, then $\pi_h(r)$ is rational or transcendental. It is rational if and only if
$P(\lambda(ir))$ is torsion.
\end{corollary}

%% file: s4_cft.tex
\section{Class field theory}\label{sec:cft}

Throughout this section $r^2=p/q$ with $\gcd(p,q)=1$, and $\tau=ir$ is a root of the primitive form $(q,0,p)$ of
discriminant $-4pq$. Put $K'=\QQ(ir)=\QQ(\sqrt{-pq})$, $K=\QQ(\sqrt{-3})$, $\cO=\ZZ[\omega]$, and
$\theta=\theta(ir)=\lambda(ir)(1-\lambda(ir))$, a real number in $(0,\frac14]$. The identity
\begin{equation}\label{eq:jtheta}
  j(\tau)=\frac{256\,(1-\lambda+\lambda^2)^3}{\lambda^2(1-\lambda)^2}=\frac{256\,(1-\theta)^3}{\theta^2}
\end{equation}
holds for all $\tau$. For a discriminant $D$ of an order of $K'$ we write $R_D$ for the ring class field of that order.
Recall that $K'(j(\cO_D))=R_D$ and that the class polynomial $H_D\in\ZZ[X]$ is the minimal polynomial of $j(\cO_D)$
\cite[\S3.4]{Sut13}. If $D\mid D'$ with $D'/D$ a square, then $R_D\subset R_{D'}$: the conductors satisfy $f\mid f'$, so among ideals
prime to $f'$ the group $P_{K',\ZZ}(f')$ of principal ideals $(\alpha)$ with $\alpha\equiv a\bmod f'\cO_{K'}$,
$a\in\ZZ$, lies in $P_{K',\ZZ}(f)$, and these groups define $R_{D'}$ and $R_D$ \cite[\S9]{Cox89}; see also
\cite[p.~7, footnote~1]{Sut13}. Finally,
$\Gal(R_D/\QQ)\cong\Pic(\cO_D)\rtimes\langle c\rangle$, with complex conjugation $c$ acting on $\Pic(\cO_D)$ by
inversion \cite[\S9]{Cox89}.

\subsection{Theta lies in a ring class field}

\begin{proposition}\label{prop:U1}
Put $D(p,q)=-4pq$ if $pq$ is odd and $D(p,q)=-16pq$ if $pq$ is even. Then $\theta(ir)\in R_{D(p,q)}$. In particular
$\theta(ir)\in R_{-16pq}$ in all cases.
\end{proposition}

\begin{proof}
\emph{Step 1: a Hauptmodul for $\Gamma_0(2)$.} Since $\lambda(\tau+2)=\lambda(\tau)$ and $\lambda(-1/\tau)=1-\lambda(\tau)$,
$\theta$ is invariant under the theta group $\Gamma_\theta=\langle S,T^2\rangle$. Moreover
$\Gamma_\theta=T\,\Gamma^0(2)\,T^{-1}$: both groups have index $3$, and
$T^{-1}ST=\left(\begin{smallmatrix}-1&-2\\1&1\end{smallmatrix}\right)\in\Gamma^0(2)$. Hence $g(\tau)=\theta(2\tau+1)$ is
$\Gamma_0(2)$-invariant, and $g=-\lambda(2\tau)/(\lambda(2\tau)-1)^2=-16q+O(q^2)$ with $q=e^{2\pi i\tau}$. Let
$t=(\eta(\tau)/\eta(2\tau))^{24}$ be the standard Hauptmodul of $\Gamma_0(2)$, with $j(2\tau)=(t+16)^3/t$. Then $g$ is
a M\"obius function of $t$. By \eqref{eq:jtheta} both $g$ and $-16/t$ satisfy $256(1-X)^3/X^2=j(2\tau)$, and the
degree-$3$ cover $X_0(2)\to X(1)$ has no nontrivial automorphisms. So $g=-16/t$, that is,
\[
  \theta(ir)=-16/t(\tau_0),\qquad \tau_0=\tfrac{ir-1}{2}.
\]
(Numerically, this holds to $40$ digits at five values of $r$, by the script \texttt{gamma0\_check.py} of Appendix~\ref{sec:computation}.)

\emph{Step 2: the point on $X_0(2)$.} The point $\tau_0$ corresponds to the pair $x_0=(E_0,C)$ with
$E_0=\CC/[1,\tau_0]$ and $C=\langle\frac12\rangle$, and $E_0/C\cong\CC/[1,ir]$ has CM by the order of discriminant
$-4pq$. The point $\tau_0$ is a root of $4q\tau^2+4q\tau+(p+q)$. There are three cases.
\begin{enumerate}
\item[(i)] $pq$ even, so $p+q$ is odd. The form $(4q,4q,p+q)$ is primitive, so $E_0$ has discriminant $-16pq$, and
  $E_0\to E_0/C$ is an ascending $2$-isogeny.
\item[(ii)] $pq\equiv1\pmod4$. Then $E_0$ corresponds to the primitive form $(2q,2q,\frac{p+q}2)$ of discriminant $-4pq$,
  so $C$ is the kernel of a horizontal $2$-isogeny. Since $-pq\equiv3\pmod4$, the order is maximal at $2$ and $2$
  ramifies in $K'$. So there is exactly one horizontal $2$-isogeny \cite[\S2.9]{Sut13}.
\item[(iii)] $pq\equiv3\pmod4$. Then $E_0$ corresponds to $(q,q,\frac{p+q}4)$ of discriminant $-pq$, and $C$ is
  descending. The Atkin--Lehner involution $w_2$, which is defined over $\QQ$, maps $x_0$ to
  $(E_0/C,E_0[2]/C)$, an ascending $2$-isogeny from discriminant $-4pq$.
\end{enumerate}

\emph{Step 3: field of definition.} By \cite[Lemma~6]{Sut13}, a curve with CM by $\cO'=\ZZ+2\cO$ has a unique
ascending $2$-isogeny, to a curve with CM by $\cO$. This holds under the standing hypothesis
$\cO^\times=\cO'^\times=\{\pm1\}$ of \cite[\S2.10]{Sut13}, i.e.\ $\mathrm{disc}(\cO)<-4$. Under that hypothesis
$\Aut$ of the source is $\{\pm1\}$, so ``unique'' means a unique kernel. In each case the kernel is therefore
intrinsic: it is the unique ascending kernel, or the unique horizontal one. Now let $\sigma\in\Gal(\Qbar/R_D)$, where
$D$ is the discriminant of the source curve. Then $\sigma$ fixes $j$ of the source, so $\sigma E\cong E$. And $\sigma$
preserves endomorphism rings, so it maps the intrinsic kernel to itself. Hence $x_0$, or $w_2(x_0)$, lies in
$Y_0(2)(R_D)$, by the moduli interpretation of $Y_0(2)$ over $\QQ$, under which $\Gal(\Qbar/\QQ)$ acts on points
through its action on pairs $(E,C)$ \cite[Ch.~7]{DS05}. The function $t$ has rational $q$-expansion coefficients, so
it lies in $\QQ(X_0(2))$ \cite[Ch.~7]{DS05}; indeed $\QQ(X_0(2))=\QQ(t)$ and $j=(t+256)^3/t^2$. We get $\theta\in R_{-16pq}$ in case (i) and $\theta\in R_{-4pq}$ in cases (ii) and (iii).

\emph{Step 4: the case outside the hypothesis.} The hypothesis $\mathrm{disc}<-4$ fails only for target $\ZZ[\zeta_3]$
or $\ZZ[i]$. This happens for $pq=3$ in case (iii) and for $pq=1$ in case (ii). For $pq=1$ we have $r=1$ and
$\theta=\frac14$. For $pq=3$ we have $r^2\in\{3,\frac13\}$, and $j(i\sqrt3)=54000$. Then
\[
  256(1-X)^3-54000X^2=-16(16X-1)(X^2+208X+16),
\]
and the quadratic factor has the negative roots $-104\pm60\sqrt3$. Since $\theta(i\sqrt3)>0$, we get
$\theta(i\sqrt3)=\theta(i/\sqrt3)=\frac1{16}\in\QQ$. In all other cases the source and target discriminants are
$\le-7$.
\end{proof}

\begin{remark}\label{rem:U1check}
Proposition~\ref{prop:U1}, and the sharper equality $K'(\theta)=R_{D(p,q)}$, were checked by exact computation in $16$ cases (script \texttt{u1\_check.gp}):
$r^2=1,2,3,4,5,6,7,\frac32,\frac52,\frac53,\frac73,13,9,\frac{11}2,\frac75,\frac{10}3$. These cover all residues of
$pq$ modulo $4$, and seven pairs with $3\mid pq$ (six distinct values of $pq$).
\begin{itemize}
\item The minimal polynomial $m$ of $\theta$ is the factor, vanishing at $\theta$, of the exact resultant
  $\mathrm{Res}_j(H_{-4pq}(j),256(1-X)^3-jX^2)$.
\item $m$ splits completely in $R_{-16pq}$ in every case, and in $R_{-4pq}$ exactly when $pq$ is odd.
\item $\deg m=h(D(p,q))$ throughout.
\end{itemize}
Examples: $\theta(i\sqrt2)=10\sqrt2-14$, $\theta(i\sqrt7)=1/256$, and $\theta(i\sqrt{5/3})$ is a root of
$65536x^2-12032x+1$.
\end{remark}

\subsection{Torsion points give ray class fields}

\begin{proposition}\label{prop:U2}
Suppose $P=P(\eta)$ is a torsion point of order $n$, with annihilator $\fn=\Ann_\cO(P)$. Then $K(\theta)=K_\fn$, the
ray class field of $K$ modulo $\fn$, and $\Gal(K_\fn/K)\cong(\cO/\fn)^\times/\mu_6$ (the quotient by the image of
$\mu_6$; the map from $\mu_6$ is not injective when $\fn\mid2$ or $\fn\mid\sqrt{-3}$). Moreover, $K(E[n])$ is Galois over
$\QQ$ and abelian over $K$, and it contains every conjugate of $\theta$.
\end{proposition}

\begin{proof}
$\Aut(E)=\mu_6$ acts by $(x,y)\mapsto(\zeta^2x,\zeta^3y)$, so the Weber function of $E$ is a constant times $x^3$, and
$\theta=-x(P)^3/64$ is a Weber function value. The $\cO$-module $\cO P\cong\cO/\fn$ equals $E[\fn]$. If
$\sigma\in\Gal(\Qbar/K)$ satisfies $\sigma P=\zeta P$ with $\zeta\in\mu_6$, then $\sigma$ acts on $E[\fn]$ as $\zeta$. So
$K(\theta)=K(h(E[\fn]))$, which is $K_\fn$ by the main theorem of complex multiplication \cite[Ch.~II,
Thm.~5.6]{Sil94}. Its Galois group is $(\cO/\fn)^\times/\mu_6$ because $h_K=1$. Finally, $E$ is defined over $\QQ$,
so $K(E[n])$ is Galois over $\QQ$. The CM is defined over $K$, so $\Gal(\Qbar/K)$ acts on $E[n]\cong\cO/n$ through
$(\cO/n)^\times$, which is abelian. And $\sigma\theta=\theta(\sigma P)$.
\end{proof}

\subsection{Comparing the two structures}

Let $R'=R_{-16pq}$, so that $\theta\in R'$ by Proposition~\ref{prop:U1}. Let $M$ be the Galois closure of $\QQ(\theta)$
over $\QQ$. Then $M\subset R'$, because $R'$ is Galois over $\QQ$, and $MK\subset K(E[n])$ by
Proposition~\ref{prop:U2}. So $\Gal(MK/K)$ is abelian, while $G=\Gal(M/\QQ)$ is a quotient of
$\Pic(\cO_{-16pq})\rtimes\langle c\rangle$.

\begin{proposition}\label{prop:U3}
Suppose $P(\eta)$ is torsion with annihilator $\fn$.
\begin{enumerate}
\item[(a)] If $K'\ne K$, then $\Gal(MK/K)$ is an elementary abelian $2$-group. Hence $(\cO/\fn)^\times/\mu_6$ has
  exponent at most $2$ (condition \textup{(E2)}), and $[\QQ(\theta):\QQ]$ is a power of $2$.
\item[(b)] If $K'=K$, i.e.\ $r^2\in3\QQ^{\times2}$, then $N(a)=a\bar a\in\mu_6\bmod\fn$ for every $a\in\cO$ prime
  to $\fn\bar\fn$ (condition \textup{(INV)}).
\end{enumerate}
\end{proposition}

\begin{proof}
Write $A$ for the image of $\Pic$ in $G$ and $\bar c$ for the image of $c$; every element of $G\setminus A$ acts on
$A$ by inversion.

(a) There are three subcases.
\begin{itemize}
\item If $K\not\subset M$, then $G\cong\Gal(MK/K)$ is abelian. An abelian quotient of a generalized dihedral group is
  an elementary abelian $2$-group, since $[a,c]=a^2$.
\item If $K\subset M$ but $K'\not\subset M$, then $A=G$ is abelian, and it contains $\bar c$, which acts by inversion.
  So again $G$ is elementary abelian of exponent $2$.
\item If $K,K'\subset M$, let $H=\Gal(M/K)$, which is abelian, and $A=\Gal(M/K')$. These are distinct subgroups of
  index $2$. Every $h\in H\setminus A$ inverts $A$ and centralizes $H\cap A$, so $H\cap A$ has exponent $2$. Also
  $h^2=(a\bar c)^2=1$. So $H$ is an elementary abelian $2$-group.
\end{itemize}
In all three subcases $\Gal(MK/K)$ is an elementary abelian $2$-group. Since $K_\fn=K(\theta)\subset MK$, its
quotient $\Gal(K_\fn/K)\cong(\cO/\fn)^\times/\mu_6$ has exponent at most $2$. Moreover $[\QQ(\theta):\QQ]$ divides
$|G|$, which is a power of $2$.

(b) Here $K_\fn=K(\theta)\subset R'$, and $R'$ is now a ring class field of $K$ itself. $\Gal(R'/K_\fn)$ is stable
under $c$, so $K_\fn$ is Galois over $\QQ$, and $c$ acts by inversion on $\Gal(K_\fn/K)$. By the equivariance of the
Artin map, $\sigma_{(\bar a)}=\sigma_{(a)}^{-1}$ on $K_\fn$ for $a$ prime to $\fn\bar\fn$. That is,
$a\bar a\in\mu_6\bmod\fn$.
\end{proof}

\subsection{Enumeration}

Both (E2) and (INV) imply:
\begin{itemize}
\item[(C)] $t^2\in\mu_6\bmod\fn$ for every rational integer $t$ prime to $\fn$.
\end{itemize}
Condition (C) passes to prime-power factors by the Chinese remainder theorem. If $\fp\mid p$ with $p\ge17$, then
$\cO/\fp\supset\FF_p$ contains $(p-1)/2>6$ distinct squares of integers, which cannot all lie in the image of $\mu_6$.
So only $p\le13$ occur. A direct computation with prime powers then shows that (C) allows exponents at most $3$
at $2$, at most $2$ at $\sqrt{-3}$, and at most $1$ at $5$, $\fp_7$, $\bar\fp_7$, $\fp_{13}$ and $\bar\fp_{13}$, and
excludes $11$. Here $\fp_7=(3+\omega)$ and $\fp_{13}=(4+\omega)$.

\begin{proposition}\label{prop:U4}
The ideals $\fn$ satisfying (E2) are exactly
\[
  1,\ \sqrt{-3},\ 3,\ 2,\ 2\sqrt{-3},\ 4,\ 4\sqrt{-3},\ \fp_7,\ \bar\fp_7,\ \sqrt{-3}\fp_7,\ \sqrt{-3}\bar\fp_7,\
  \fp_{13},\ \bar\fp_{13}.
\]
Those satisfying (INV) are exactly $1,\sqrt{-3},3,2,2\sqrt{-3},6,4,\fp_7,\bar\fp_7$. Consequently, if
$P(\lambda(ir))$ is torsion then $P\in E[12]\cup E[21]\cup E[13]$. If moreover $K'=K$, then
$P\in E[12]\cup E[\fp_7]\cup E[\bar\fp_7]$.
\end{proposition}

\begin{proof}
This is an exact computation over all products of the allowed prime powers (script \texttt{ray\_enum.py}). Each
condition reduces to its prime-power components: for (E2), $G_i^2$ must lie in the elements of $\mu_6$ that are
trivial in the other components; (INV) is treated the same way, with $a\mapsto a\bar a$. The E2 list agrees with an
independent computation of the ray class groups $\mathrm{Cl}_\fn(K)$ with PARI's \texttt{bnrinit} (script \texttt{ref\_e2.gp}).
\end{proof}

%% file: s5_finite.tex
\section{The finite check and the proof of Theorem~\ref{thm:main}}\label{sec:finite}

By Proposition~\ref{prop:U4} it suffices to list the torsion points $P\in E[12]\cup E[21]\cup E[13]$ whose value
$\theta=-x(P)^3/64$ is real and lies in $(0,\frac14]$. We factor the division polynomials $\psi_{12},\psi_{21},\psi_{13}$
over $\QQ$ (PARI's \texttt{elldivpol} includes the $2$-torsion factor for even $n$). For each factor $f(x)$ we compute
the polynomial $\mathrm{Res}_x(f(x),64T+x^3)$ in $\theta=T$, factor it, and keep the real roots in $(0,\frac14]$
(script \texttt{torsion\_check.gp}). Since $\theta$ depends only on $x^3$, and $\theta(\eta)=\theta(1-\eta)$, this
covers all points, all their conjugates, and both branches $\eta$ and $1-\eta$. The result is Table~\ref{tab:finite}.
An independent check (script \texttt{ref\_tors.gp}) recomputes the seven $\theta$ values from the lattice points $(a\omega_1+b\omega_2)/n$, without division
polynomials, at $120$ digits.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llllll@{}}
\toprule
torsion & $\deg\theta$ & $\theta$ & $I_\eta(\frac13,\frac13)$ & $r$ with $\theta(ir)=\theta$ & rejected by \\
\midrule
$E[12]$ & $1$ & $1/4$ & $1/2$ & $1$ & --- (the square) \\
$E[12]$ & $4$ & $0.0757370325\ldots$ & $1/4$ & $1.6629100220\ldots$ & Lemma~\ref{lem:row2} \\
$E[21]$ & $6$ & $0.1061286002\ldots$ & $2/7$ & $1.5353774981\ldots$ & (a) deg.; (b) $\theta\notin\QQ$ \\
$E[21]$ & $12$ & $0.0156921783\ldots$ & $1/7$ & $2.1973190066\ldots$ & (a) deg.; (b) $\theta\notin\QQ$ \\
$E[21]$ & $12$ & $0.2283131421\ldots$ & $3/7$ & $1.1478195470\ldots$ & (a) deg.; (b) $\theta\notin\QQ$ \\
$E[13]$ & $24$ & $0.0194819926\ldots$ & $2/13$ & $2.1265507976\ldots$ & (a) deg.; (b) excl. \\
$E[13]$ & $24$ & $0.1968860735\ldots$ & $5/13$ & $1.2513484145\ldots$ & (a) deg.; (b) excl. \\
\bottomrule
\end{tabular}
\caption{All torsion points in $E[12]\cup E[21]\cup E[13]$ with $\theta\in(0,\frac14]$. The minimal polynomial of
$\theta$ in row~2 is $T^4+134T^3-84T^2+32T-2$. The values of $I_\eta$ and $r$ are numerical, at $40$ digits or more;
the values of $I_\eta$ are rational by Theorem~\ref{thm:A}. The column $r$ is the unique $r\ge1$ with
$\theta(ir)=\theta$; none of these $r$ has $r^2\in\QQ$ except $r=1$. Rows 1--5 are computed by
\texttt{candidate\_r.py}, rows 6--7 by \texttt{ref\_tors.gp}.}
\label{tab:finite}
\end{table}

\begin{lemma}\label{lem:row2}
No $r>0$ with $r^2\in\QQ$ satisfies $\theta(ir)=\theta_2$, where $\theta_2=0.0757\ldots$ is the root of
$T^4+134T^3-84T^2+32T-2$ in row~2.
\end{lemma}

\begin{proof}
We may take $r\ge1$, since $\theta(i/r)=\theta(ir)$. By \eqref{eq:jtheta}, $j(ir)=256(1-\theta_2)^3/\theta_2^2$ is a
root of the irreducible polynomial
\[
  j^2-34560j-23887872,\qquad\text{with roots } 17280\pm10368\sqrt3,
\]
and is real and at least $1728$, so $j(ir)=17280+10368\sqrt3=35237.90\ldots$. Suppose $r^2=p/q$. Then the minimal
polynomial of $j(ir)$ is $H_{-4pq}$ \cite[\S3.4]{Sut13}, so this quadratic equals $H_{-4pq}$. But $j(i\sqrt{pq})$,
attached to the principal form $(1,0,pq)$, is also a root of $H_{-4pq}$, and it is real and at least $1728$, so
$j(i\sqrt{pq})=j(ir)$. Since $j$ is injective on $\{it:t\ge1\}$, we get $\sqrt{pq}=r=\sqrt{p/q}$. So $q=1$ and $r^2=p$
is an integer. But $j(it)$ increases with $t\ge1$, and $j(i\sqrt2)=8000<j(ir)<54000=j(i\sqrt3)$. So $2<r^2<3$, a
contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $r>0$, $r^2=p/q\in\QQ$, $r\ne1$, and suppose that $\pi_h(r)$ is algebraic. By
Corollary~\ref{cor:Aprime}, $\pi_h(r)$ is then rational and $P=P(\lambda(ir))$ is torsion. By
Proposition~\ref{prop:U4}, $P\in E[12]\cup E[21]\cup E[13]$, so $\theta(ir)$ is one of the seven values in
Table~\ref{tab:finite}.
\begin{itemize}
\item Row~1 gives $\theta=\frac14$, hence $\lambda(ir)=\frac12$ and $r=1$, which is excluded.
\item Row~2 is excluded by Lemma~\ref{lem:row2}.
\item Rows~3--7 have $[\QQ(\theta):\QQ]\in\{6,12,24\}$, which is not a power of $2$. So they are excluded in case (a)
  of Proposition~\ref{prop:U3}.
\item In case (b) ($K'=K$), Proposition~\ref{prop:U4} allows only $E[12]\cup E[\fp_7]\cup E[\bar\fp_7]$. A point of
  $E[\fp_7]$ has $K(\theta)=K_{\fp_7}=K$, because $|(\cO/\fp_7)^\times|=6=|\mu_6|$. So $\theta\in K\cap\RR=\QQ$. No
  rational $\theta$ occurs in rows~3--5, and rows~6--7 come from $E[13]$, which is not allowed.
\end{itemize}
Hence $\pi_h(r)$ is transcendental.
\end{proof}

\begin{remark}
The control case $r=1$ passes every step, as it must. $P(\frac12)$ has order $2$, its annihilator $\fn=2\cO$ satisfies
(E2) and (INV) because $(\cO/2)^\times=\FF_4^\times$ is the image of $\mu_6$, and $\theta=\frac14$ survives the table.
Rows~2--7 show that the following statement is false: ``$I_\eta(\frac13,\frac13)$ is transcendental for
all algebraic $\eta\ne\frac12$''. They are rejected only because $\theta$ must come from a CM point $ir$ with
$r^2\in\QQ$.
\end{remark}

%% file: s6_examples.tex
\section{Examples}\label{sec:examples}

For three aspect ratios, transcendence follows directly from Corollary~\ref{cor:Aprime} and an exact computation, with
no need for Section~\ref{sec:cft}.

\begin{proposition}\label{prop:examples}
The numbers
\begin{gather*}
  \pi_h(\sqrt3)=0.2325401026944223344\ldots,\\ \pi_h(\sqrt2)=0.3243531061993447608\ldots,\\
  \pi_h(2)=0.1756468938006552391\ldots
\end{gather*}
are transcendental.
\end{proposition}

\begin{proof}
For each value we give $\eta$ and $P=P(\eta)$, and check exactly in PARI, over the number field generated by the
coordinates (script \texttt{ellcheck.gp}), that $P$ has infinite order.
\begin{itemize}
\item $r=\sqrt3$: $\eta=(2-\sqrt3)/4$ and $\theta=\frac1{16}$, so $P=(-\sqrt[3]4,\,-2\sqrt3)$ over $\QQ(\sqrt[3]4,\sqrt3)$.
  PARI's \texttt{ellorder} returns $0$, i.e.\ infinite order, and the canonical height is $3.6025\ldots$.
\item $r=\sqrt2$: $\eta=3-2\sqrt2$ and $\theta=2(\sqrt2-1)^3$, so $P(\sqrt2)=(-4\sqrt[3]2(\sqrt2-1),\,20-16\sqrt2)$.
\item $r=2$: $\eta=17-12\sqrt2$ and $\theta=4\sqrt2(\sqrt2-1)^6$, so $P(2)=(-4\cdot2^{5/6}(\sqrt2-1)^2,\,132-96\sqrt2)$.
\end{itemize}
The last two points lie over $\QQ(2^{1/6})$, and both have infinite order.
\end{proof}

\begin{proposition}\label{prop:relation}
$P(\sqrt2)+P(2)=(4\sqrt[3]2,12)$, a point of order $6$. Consequently $\pi_h(\sqrt2)+\pi_h(2)=\frac12$.
\end{proposition}

\begin{proof}
The addition is exact (script \texttt{ellcheck.gp}). The real sublattice of $\Lambda$ is $\ZZ\omega_1$, with
$\omega_1=2.6499\ldots$ the real period, and $L(1)=B(\frac13,\frac13)/6=\omega_1/3$. (Since $3L(1)\in\ZZ\omega_1$, the numerical value $3L(1)/\omega_1=1.000\ldots$
determines this.) Since $P(\sqrt2)+P(2)-2Q_0$ has
order dividing $6$, the real number $L(\lambda(i\sqrt2))+L(\lambda(2i))$ lies in $\frac16\ZZ\omega_1$. So the sum of
the two values lies in $\frac12\ZZ$. It also lies in $(0,2)$, and numerically it equals $0.5$ to $60$ digits. Hence it
is $\frac12$.
\end{proof}

This is consistent with Theorem~\ref{thm:A}. Schneider's theorem constrains the ratio of two elliptic logarithms. A
rational relation among three of them, here $L(\eta_1)+L(\eta_2)=\frac12L(1)$, is allowed.

\subsection*{Numerical checks}
All of the following computations are in Appendix~\ref{sec:computation}.
\begin{itemize}
\item The convention $\eta=\lambda(ir)$ agrees to $50$ digits with the Schwarz--Christoffel cross-ratio
  $((1-k)/(1+k))^2$, where $r=2K(k)/K'(k)$.
\item The hypergeometric formula \eqref{eq:cardy} agrees with direct quadrature and with the elliptic logarithm of
  Proposition~\ref{prop:ellog}.
\item For the $278$ values $r^2=p/q\ge1$ with $p,q\le30$, $\pi_h(r)$ is within $10^{-40}$ of a rational with
  denominator at most $10^4$ only for $r=1$.
\item Among the same values (all with $r\ge1$, which excludes the trivial relation $\pi_h(r)+\pi_h(1/r)=1$), the
  only relation $a\pi_h(r_1)+b\pi_h(r_2)\in\QQ$ with coprime $|a|,|b|\le3$ and denominator at most $144$ is that of
  Proposition~\ref{prop:relation}. This search works at $45$ digits with tolerance $10^{-35}$.
\end{itemize}

%% file: s_sle.tex
\section{Other SLE observables}\label{sec:sle}

The method of Section~\ref{sec:schneider} applies to any SLE observable given by an integral on a curve of genus one.
We treat Schramm's left passage probability, the boundary hitting probability of SLE$_\kappa$, and Watts' formula.
Here $\zeta,\sigma$ are the Weierstrass functions, $\eta_1$ is a quasi-period (not $\eta=\lambda(ir)$), and
$\rho=e^{2\pi i/3}$. Scripts are in \texttt{anc/sle/}.

\subsection{Schramm's left passage probability}
Let $\kappa\in(0,8)$ and $a=4/\kappa$. The probability that chordal SLE$_\kappa$ in $\mathbb H$ from $0$ to $\infty$
passes to the left of $x_0+iy_0$ is \cite[Thm.~2]{Sch01}
\begin{equation}\label{eq:schramm}
  P_\kappa(t)=\tfrac12+C_\kappa\int_0^t(1+s^2)^{-a}\,ds,\qquad C_\kappa=\frac{\Gamma(a)}{\sqrt\pi\,\Gamma(a-\frac12)},\qquad
  t=x_0/y_0 .
\end{equation}
Note $P_\kappa(-t)=1-P_\kappa(t)$. For rational $\kappa$ write $a=k/m$ in lowest terms; the differential
$\nu_\kappa=(1+s^2)^{-a}ds=w^{-k}ds$ lives on $C_m:w^m=1+s^2$, which by Riemann--Hurwitz has genus
$(m-\gcd(m,2))/2$. So the genus is $0$ exactly for $\kappa=8/n$ ($n\ge2$), and $1$ (we call $\kappa$ \emph{elliptic})
exactly for
$\kappa\in\{\frac{12}k:k\ge2,\ 3\nmid k\}=\{6,3,\frac{12}5,\frac{12}7,\ldots\}$ ($m=3$) or
$\kappa\in\{\frac{16}k:k\ge3\text{ odd}\}=\{\frac{16}3,\frac{16}5,\ldots\}$ ($m=4$).
For $m=3$, $(X,Y)=(w,s)$ identifies $C_3$ with $E_3:Y^2=X^3-1$ (CM by $\ZZ[\rho]$). For $m=4$,
$(X,Y)=(2(w^2+s),\,4w(w^2+s))$ identifies $C_4$ with $E_4:Y^2=X^3+4X$ (CM by $\ZZ[i]$). We use $du=dX/(2Y)$, the
real period $\omega_1$ and $\eta_1=2\zeta(\omega_1/2)$. Let $A_t$ be the image of $(t,(1+t^2)^{1/m})$, so
$A_t=((1+t^2)^{1/3},t)$ for $m=3$, and $A_t=(2(d+t),\,4\sqrt d\,(d+t))$ with $d=\sqrt{1+t^2}$ for $m=4$. Let $u_t$ be
its real elliptic logarithm, continuous in $t$, with $u_0=\omega_1/2$ for $m=3$ and $u_0=\frac34\omega_1$ ($A_0=(2,4)$)
for $m=4$. The line $s\in\RR$ covers $E_3(\RR)\setminus\{O\}$, and the half $Y>0$ of $E_4(\RR)$, from $T=(0,0)$ to $O$.
Put $c_3=1$, $c_4=\frac12$, and $\kappa_0=6$, resp.\ $\frac{16}3$. Since $\nu_6=3\,du$ and $\nu_{16/3}=4\,du$,
\begin{equation}\label{eq:kappa0}
  P_6(t)=u_t/\omega_1,\qquad P_{16/3}(t)=2u_t/\omega_1-1 .
\end{equation}

\begin{lemma}[eigenline lemma]\label{lem:eigen}
For elliptic $\kappa$, $\nu_\kappa=\alpha\,du+\beta\,\wp(u)du+df$ with $\alpha,\beta\in\Qbar$, $f\in\Qbar(E_m)$ and
$\alpha\beta=0$: $\beta=0$ if $k\equiv2\pmod3$ ($m=3$) or $k\equiv3\pmod4$ ($m=4$), and $\alpha=0$ otherwise. So
$\nu_\kappa$ is purely of the first or purely of the second kind, with no third-kind part. Moreover
$\Omega_\kappa:=\alpha\omega_1-\beta\eta_1=C_\kappa^{-1}/c_m>0$ and
\begin{equation}\label{eq:Pgeneral}
  P_\kappa(t)=\tfrac12+\bigl(\alpha(u_t-u_0)-\beta(\zeta(u_t)-\zeta(u_0))+f(A_t)-f(A_0)\bigr)/(c_m\Omega_\kappa).
\end{equation}
\end{lemma}

\begin{proof}
$g:(s,w)\mapsto(s,\zeta_mw)$ gives $g^*\nu_\kappa=\zeta_m^{-k}\nu_\kappa$. For $m=3$, $g=[\rho]$; for $m=4$, $g$ does
not fix $O$, and $g=\tau_T\circ[i]$, translation by $T=(0,0)$ composed with $[i]:(X,Y)\mapsto(-X,iY)$, so that
$g^2=[-1]$. Every pole of $\nu_\kappa$ is fixed by $g$ (for $m=3$ the poles lie over $w=0$ and $\infty$) or by
$g^2=[-1]$, which acts on $\nu_\kappa$ by $-1$ (for $m=4$ the poles are $2$-torsion). An eigen-differential with
eigenvalue $\ne1$ under an automorphism fixing $P$ has residue $0$ at $P$. So $\nu_\kappa$ is of the second kind and
$[\nu_\kappa]\in\Qbar[du]\oplus\Qbar[\wp\,du]$ \cite[Lemma~18.2]{HW22}. Translations act trivially on
$H^1_{\mathrm{dR}}$, so $g^*$ acts there as $[\rho]^*$, resp.\ $[i]^*$, which has distinct eigenvalues on $[du]$ and
$[\wp\,du]$; so $[\nu_\kappa]$ lies on one eigenline, and comparing with $\nu_{\kappa_0}\in\QQ^\times du$ gives the
congruences. The real period: for $m=3$ the
real loop gives $C_\kappa^{-1}$; for $m=4$, $[-1]$ swaps the two halves and negates $\nu_\kappa$, so the loop gives
$2C_\kappa^{-1}$.
\end{proof}

For instance, $P_3(t)=(t(1+t^2)^{-1/3}+\zeta(u_t))/\eta_1$ and $P_{12/5}(t)=(u_t+t(1+t^2)^{-2/3})/\omega_1$ on $E_3$
(to $10^{-108}$, \texttt{schramm\_check.gp}).

\begin{lemma}\label{lem:dominance-torsion}
(i) (Dominance.) If $\frac12<a'<a$, then $P_{4/a}(t)>P_{4/a'}(t)$ for $t>0$.
(ii) Let $\kappa$ be elliptic, $t$ algebraic, and $A_t$ torsion. Then $P_\kappa(t)=P_{\kappa_0}(t)+\delta/(c_m\Omega_\kappa)$
with $\delta\in\Qbar$.
\end{lemma}

\begin{proof}
(i) $P_{4/a}$ is the distribution function of the symmetric density $f_a\propto(1+s^2)^{-a}$, and $f_a/f_{a'}$
decreases in $|s|$; so $f_a-f_{a'}$ changes sign once on $(0,\infty)$ and $P_{4/a}-P_{4/a'}$, which vanishes at $0$
and $\infty$, is positive in between.
(ii) $E_m(\RR)$ is connected, so $u_t=q\omega_1$ with $q\in\QQ$. For $u=\frac pN\omega_1\notin\Lambda$, telescoping
$g(z)=\zeta(z+u)-\zeta(z)-\zeta(u)\in\Qbar(\wp(z),\wp'(z))$ over $z,z+u,\ldots$ gives $N\zeta(u)-p\eta_1\in\Qbar$.
Put this into \eqref{eq:Pgeneral} and compare with \eqref{eq:kappa0}.
\end{proof}

\begin{theorem}\label{thm:left}
Let $t\ne0$ be real algebraic.
(a) If $\kappa=8/n$, $n\ge3$ odd, then $P_\kappa(t)\in\Qbar$.
(b) $P_4(t)=\frac12+\frac1\pi\arctan t$ is rational or transcendental.
(c) If $\kappa=4/n$, $n\ge2$, then $P_\kappa(t)$ is transcendental.
(d) If $\kappa\in\{6,\frac{16}3\}$, then $P_\kappa(t)$ is rational or transcendental, and rational iff $A_t$ is torsion.
(e) For every other elliptic $\kappa$ ($3,\frac{12}5,\frac{16}5,\ldots$), $P_\kappa(t)$ is transcendental, also when
$A_t$ is torsion.
\end{theorem}
Cases (a)--(c) are the genus-$0$ values and (d)--(e) the elliptic ones; for genus $\ge2$ we prove nothing.

\begin{proof}
(a) With $s=\tan\theta$ the integral is $\int\cos^{n-2}\theta\,d\theta$, a polynomial in $s/\sqrt{1+s^2}$, and
$C_\kappa\in\QQ$. (b) With $z=(1+it)/(1-it)$, $\arctan(t)/\pi=\log z/\log(-1)/2$; apply Gelfond--Schneider
\cite[Thm.~8]{Wal08}. (c) Now $C_\kappa\in\QQ\pi^{-1}$ and the integral is $R_n(t)+c_n\arctan t$, with $c_n\in\QQ^\times$
and $R_n(t)$ a positive combination of $t(1+t^2)^{-j}$, so $R_n(t)\ne0$. An algebraic value gives
$\beta_0+\beta_1\log(-1)+\beta_2\log z=0$ with $\beta_0\in\Qbar^\times$. If $\log(-1)$ and $\log z$ are
$\QQ$-linearly independent, this contradicts Baker's theorem \cite{Bak66}, \cite[Thm.~9]{Wal08}. Otherwise
$\arctan(t)/\pi\in\QQ$ (e.g.\ $t=1$), $\log z\in\QQ\log(-1)$, and the relation reads $\beta_0+\beta'\pi i=0$ with
$\beta'\in\Qbar$; as $\beta_0\ne0$, this would make $\pi$ algebraic.
(d) If $P_{\kappa_0}(t)\in\Qbar$, then $u_t/(\omega_1/2)\in\Qbar$ by \eqref{eq:kappa0}, hence lies in $K\cap\RR=\QQ$
by Corollary~\ref{cor:schneider}, so $A_t$ is torsion; the converse is clear.
(e) Torsion $A_t$: $\Omega_\kappa$ is an algebraic multiple of $\omega_1$ or of $\eta_1$, both transcendental by
Schneider \cite{Sch37}, \cite[Thm.~20(1)]{Wal08}. So an algebraic $P_\kappa(t)$ forces $\delta=0$ in
Lemma~\ref{lem:dominance-torsion}(ii), i.e.\ $P_\kappa(t)=P_{\kappa_0}(t)$, contradicting dominance.
Non-torsion, first kind: an algebraic value is a $\Qbar$-relation among $1,u_t,\omega_1$ with coefficient $\alpha\ne0$
on $u_t$. Since $\Lambda\otimes\QQ=K\omega_1$, $u_t$ and $\omega_1$ are $K$-independent, and Masser's theorem
\cite{Mas75}, \cite[Thm.~27]{Wal08} excludes this.
Non-torsion, second kind: with $w=u_t-u_0$ (the logarithm of the non-torsion point $A_t-A_0$), the addition theorem
gives $\zeta(u_t)-\zeta(w)-\zeta(u_0)\in\Qbar$, so an algebraic value is a $\Qbar$-relation among $1,\eta_1,\zeta(w)$
with coefficient $-\beta\ne0$ on $\zeta(w)$. This is excluded by a theorem of Huber and W\"ustholz: \emph{for $E$ with
CM over $\Qbar$ and $\exp(w)\in E(\Qbar)$ non-torsion, $1,\omega_1,\eta_1,w,\zeta(w)$ are $\Qbar$-linearly independent}.
This is \cite[Prop.~11.3]{HW22} (the $1$-motive $[\ZZ\to G]$, $G$ an extension of $E$ by $\mathbb G_m$ non-split up to
isogeny, has a $9$-dimensional period space) read through \cite[Summary~18.1]{HW22}, which identifies the periods of a
path from $v$ to $v+w$ as $w$ and $-\zeta(w)$ plus an algebraic number; see the proof of \cite[Thm.~18.4]{HW22}.
(Numbering from arXiv:1805.10104v8; not checked against the book.) It also follows from W\"ustholz's analytic subgroup
theorem \cite{Wus89} on $\mathbb G_a\times E^\natural\times E^\natural$.
\end{proof}

\begin{lemma}\label{lem:tors-bound}
For $k,A\in\QQ^\times$, torsion points of $y^2=x^3+k$ over $\QQ$ have order dividing $6$, and those of $y^2=x^3+Ax$ order
dividing $4$; if $-A\notin(\QQ^\times)^2$, the latter has a rational point of order $4$ iff $A\in4(\QQ^\times)^4$.
\end{lemma}

\begin{proof}
For good $p\equiv2\pmod3$, resp.\ $p\equiv3\pmod4$, $\#E(\FF_p)=p+1$. Reduction is injective on prime-to-$p$ torsion
\cite[Prop.~VII.3.1]{Sil09}, and Dirichlet's theorem gives such $p$ with $4\nmid p+1$ and $9\nmid p+1$ (resp.\
$8\nmid p+1$), and with $\ell\nmid p+1$ for any given prime $\ell\ge5$ (resp.\ $\ell\ge3$). A point of order $4$ doubles to $(0,0)$, so $x^2=A$ and $y^2=2Ax$; with $A=e^2$ this forces
$e=\pm2f^2$. Conversely $(2f^2,4f^3)$ has order $4$ when $A=4f^4$.
\end{proof}

\begin{theorem}\label{thm:rational-slope}
For $t\in\QQ\setminus\{0\}$, $P_6(t)$ is transcendental. (E.g.\ $P_6(1)=0.61627\ldots$.)
\end{theorem}
The analogue for $\kappa=\frac{16}3$ holds in the stronger form ``$t^2\in\QQ_{>0}$'': see
Proposition~\ref{prop:hit}(iv) below.

\begin{proof}
By Theorem~\ref{thm:left}(d) and $P_6(-t)=1-P_6(t)$ we show that $A_t$ has infinite order, for $t>0$.
With $d=1+t^2$, $(X,Y)\mapsto(d^{2/3}X,dY)$ maps $E_3$ to $y^2=x^3-d^2$ and $A_t$ to $(d,dt)\in E(\QQ)$. This
curve has no rational $3$-torsion (the flexes have $x=0$, $y^2=-d^2$, or $x^3=4d^2$, $y^2=3d^2$), and $dt\ne0$; so by
Lemma~\ref{lem:tors-bound} the point is not torsion.
\end{proof}

\begin{remark}[controls]\label{rem:sle-controls}
(1) $A_{\sqrt3}=(\sqrt[3]4,\sqrt3)\in E_3$ has order $3$ and $P_6(\sqrt3)=\frac23$, while at the same point
$P_3(\sqrt3)=\frac23+\sqrt3\,4^{2/3}/(12\eta_1)$ and $P_{12/5}(\sqrt3)=\frac23+\sqrt3\,4^{-2/3}/\omega_1$ are transcendental:
$\delta\ne0$, as dominance requires. (2) $P_{8/3}(t)=\frac12+t/(2\sqrt{1+t^2})$ is algebraic and no curve of genus one
appears. (3) For $\kappa=4$ there is no term $R_n$, Baker does not engage, and $P_4(1)=\frac34$. (4) For the FK--Ising
value $\frac{16}3$, $A_{\sqrt3}+A_{\sqrt8}=(2,4)$ although both summands have infinite order (\texttt{fk\_pair.gp}); by
\eqref{eq:kappa0}, $P_{16/3}(\sqrt3)+P_{16/3}(\sqrt8)=\frac32$, a rational relation between two transcendental values
(Proposition~\ref{prop:hit}(iv)), as in Proposition~\ref{prop:relation}.
\end{remark}

\subsection{Boundary hitting}
For $4<\kappa<8$ and $0<x<1$, the probability that chordal SLE$_\kappa$ hits $[1-x,1]$ is
$P^{\mathrm{hit}}_\kappa(x)=I_x(\frac8\kappa-1,1-\frac4\kappa)$. This is classical: it was first proved by Rohde and
Schramm \cite[Lemma~6.6]{RS05}, in hypergeometric form, for the first point $X$ of the trace on $[1,\infty)$ (scale
$[1-x,1]$ to $[1,1/(1-x)]$); see also \cite[Prop.~6.34]{Law05}, and \cite{Dub03}, where by Prop.~1 and the corollaries
after it $1/X$ has the beta law $B(1-\frac4\kappa,\frac8\kappa-1)$. In outline: for $0<x'<y'$ the ratio
$Z=(g_t(x')-W_t)/(g_t(y')-W_t)$ is, after a time change, a diffusion on $(0,1)$ whose harmonic function is
$\int_0^zs^{-4/\kappa}(1-s)^{8/\kappa-2}ds$; the trace hits $[x',y']$ iff $Z$ reaches $0$ (the swallowing time of
$x'$ comes first), while $Z\to1$ means that $[x',y']$ is swallowed at once without being hit. Take $x'/y'=1-x$. At
$\kappa=6$ this is Cardy's $I_x(\frac13,\frac13)$.

\begin{proposition}\label{prop:hit}
(i) For rational $\kappa\in(4,8)$ the integrand of $P^{\mathrm{hit}}_\kappa$ has genus $(N-\gcd(N,2))/2$, $N\ge3$ the
denominator of $4/\kappa$; genus one only for $\kappa=6,\frac{16}3$.
(ii) $P^{\mathrm{hit}}_{16/3}(\sin^2\varphi)=2P_{16/3}(\tan\varphi)-1$ for $0<\varphi<\frac\pi2$; equivalently
$P^{\mathrm{hit}}_{16/3}(x)=1-\frac2\varpi\operatorname{arcsl}((1-x)^{1/4})$ (lemniscatic arcsine, $\varpi=2\operatorname{arcsl}1$).
(iii) For algebraic $x\in(0,1)$, $P^{\mathrm{hit}}_{16/3}(x)$ is rational or transcendental, rational iff $A_t\in E_4$ is
torsion, $t=\sqrt{x/(1-x)}$.
(iv) For rational $x\in(0,1)$ it is transcendental. Equivalently, $P_{16/3}(t)$ is transcendental for every real $t\ne0$
with $t^2\in\QQ_{>0}$ (in particular for $t\in\QQ\setminus\{0\}$).
\end{proposition}

\begin{proof}
(i) With $4/\kappa=k/N$ the integrand is single-valued on $w^N=s^2/(1-s)$, branched over $0,1,\infty$ with exponents
$2,-1,-1$. (ii) $s=\sin^2\theta$ and $s=\tan\theta$ turn both integrands into multiples of $\cos^{-1/2}\theta\,d\theta$,
and both sides equal $0$ at $\varphi=0$ and $1$ at $\varphi=\frac\pi2$. (iii) follows from (ii) and
Theorem~\ref{thm:left}(d). (iv) Here $A_t=(2(1+\sqrt x)/v^2,4(1+\sqrt x)/v^3)$, $v=(1-x)^{1/4}$. The isomorphism
$(X,Y)\mapsto(\mu^2X,\mu^3Y)$, $\mu=\sqrt x\,v$, to $E_x:y^2=X^3+4x^2(1-x)X$ maps $2A_t$ to the rational point
$(x^2,x^2(2-x))$ (\texttt{twist\_points.py}), which is not $2$-torsion. By Lemma~\ref{lem:tors-bound} it is torsion only
if $x^2(1-x)=f^4$; then $e=f^2/x$ has $e^2=1-x$ and $f^2=e-e^3$, a rational point on $y^2=X^3-X$ with $X=-e\notin\{0,\pm1\}$,
which Fermat excludes. For the second form put $x=t^2/(1+t^2)\in\QQ\cap(0,1)$ in (ii), and use
$P_{16/3}(-t)=1-P_{16/3}(t)$.
\end{proof}
Control: at the irrational $x=2\sqrt2-2$ the proof fails at the fourth-power step, since
$x^2(1-x)=4(\sqrt2-1)^4=(2-\sqrt2)^4$ is a fourth power in $\QQ(\sqrt2)$. Indeed $(x^2,x^2(2-x))$ then has order $4$
on $E_x$ (\texttt{control\_exact.gp}), so $A_t$ has order $8$ and $4A_t=T$; as $u_t\in(\frac12\omega_1,\omega_1)$ and
$P^{\mathrm{hit}}_{16/3}(x)=4u_t/\omega_1-3\in(0,1)$ by (ii) and \eqref{eq:kappa0}, this gives
$P^{\mathrm{hit}}_{16/3}(x)=\frac12$ exactly.

\subsection{Watts' formula}
Let $\pi_{hv}(r)$ be the probability that one cluster joins all four sides of the $r\times1$ rectangle, and $N_h(r)$ the
expected number of clusters crossing horizontally \cite[\S1]{Mai03}. Watts' formula \cite[eq.~(4.2)]{Wat96}, proved
by Dub\'edat \cite[Prop.~16]{Dub06}, is
\begin{equation}\label{eq:watts}
  \pi_{hv}(r)=\pi_h(r)-\frac{\sqrt3}{2\pi}\,G(\eta),\qquad G(\eta)=\eta\,{}_3F_2\bigl(1,1,\tfrac43;2,\tfrac53;\eta\bigr),\qquad
  \eta=\lambda(ir).
\end{equation}

\begin{proposition}\label{prop:watts}
(W1) \cite[Cor.~4.2.1]{Mai03}, \cite[Cor.~17]{Dub06}: $\pi_{hv}(1)=\frac14+\frac{\sqrt3}{4\pi}\log\frac{27}{16}$.
Cardy's predicted formula for $N_h$ \cite{Car00}, \cite[Formula~2.3, Cor.~4.3.1]{Mai03} gives
$N_h(1)=\frac38+\frac{\sqrt3}{8\pi}\log\frac{27}4$.
(W2) $\pi_{hv}(1)$ is transcendental, and so is the predicted value $\frac38+\frac{\sqrt3}{8\pi}\log\frac{27}4$ of $N_h(1)$.
(W3) For $r>0$, with $P(\eta)$, $Q_0$ as in Section~\ref{sec:curve} and $\lambda_\infty$ the archimedean N\'eron local
height on $y^2=x^3+16$ (normalised as in \cite[Thm.~VI.1.1]{Sil94}; on $E(\RR)$,
$\lambda_\infty(u)=\frac{\eta_1u^2}{2\omega_1}-\log\sigma(u)-\frac1{12}\log|\Delta|$, $\Delta=-110592$),
\[
  \pi_{hv}(r)-\pi_h(r)\pi_h(1/r)=\tfrac{3\sqrt3}{\pi}\bigl(\lambda_\infty(P(\eta))-\lambda_\infty(Q_0)\bigr),\qquad
  \lambda_\infty(Q_0)=-\tfrac14\log3 .
\]
\end{proposition}
The left side of (W3) is the covariance of the horizontal and vertical crossing events. Watts' formula, hence
$\pi_{hv}$, is a theorem \cite{Dub06}; Cardy's formula for $N_h$ is a conformal field theory prediction, and we know of
no rigorous proof, so the statements about $N_h(1)$ in (W1)--(W2) are conditional on it.

\begin{proof}
(W2) An algebraic $\pi_{hv}(1)$ would make $\log(27/16)/\log(-1)$ algebraic; it is not real, so it is irrational,
and Gelfond--Schneider \cite[Thm.~8]{Wal08} applies. Likewise for $\frac38+\frac{\sqrt3}{8\pi}\log\frac{27}4$.
(W3) By Euler's transformation, $G'={}_2F_1(1,\frac43;\frac53;\eta)=\frac23\eta^{-2/3}(1-\eta)^{-2/3}B_\eta(\frac23,\frac23)$.
In Proposition~\ref{prop:ellog}, $ds=6w^2dz$ and $w=-\wp(z)/4$, so $B_\eta(\frac23,\frac23)=\int w^{-1}ds=\frac32(\zeta(u_P)-\zeta(u_0))$,
with $u_0=u(Q_0)=\omega_1/3$, $u_P=u_0+L(\eta)$. Comparing derivatives at $\eta>0$ and values at $0$,
$G=6(\log\sigma(u_P)-\log\sigma(u_0)-\zeta(u_0)L)$. Here $\zeta(u_0)=\eta_1/3$ (apply
$(\zeta(a)+\zeta(b)+\zeta(c))^2=\wp(a)+\wp(b)+\wp(c)$, $a+b+c=0$, to $a=b=u_0$, $c=u_0-\omega_1$, with $\wp(u_0)=0$).
Next, $\eta_1\omega_1=2\pi\sqrt3$. The quasi-period map $\omega\mapsto\eta(\omega)$ is $\ZZ$-linear on $\Lambda$, so
$\RR$-linear, $\eta(\omega)=a\omega+b\bar\omega$; as $\rho\Lambda=\Lambda$, homogeneity gives
$\eta(\rho\omega)=\bar\rho\,\eta(\omega)$, which forces $a=0$. Legendre's relation then gives
$\eta(\omega)=c\bar\omega$ with $c=\pi/\mathrm{covol}(\Lambda)$. For $y^2=x^3+16$ the real period $\omega_1$ is $\sqrt3$
times a minimal vector: $\Lambda$ has the basis $\omega_1$, $\omega_2=\frac{\omega_1}2+\frac{i\omega_1}{2\sqrt3}$, with
$|\omega_2|=\omega_1/\sqrt3$ (numerically $\omega_1=2.64996\ldots$). Hence $\mathrm{covol}(\Lambda)=\omega_1^2/(2\sqrt3)$ and
$\eta_1\omega_1=c\,\omega_1^2=2\pi\sqrt3$. (Were $\omega_1$ a minimal vector, one would get $2\pi/\sqrt3$.)
Inserting $\lambda_\infty$ and $L=\pi_h\omega_1/3$,
$G/6=-(\lambda_\infty(u_P)-\lambda_\infty(u_0))+\eta_1L^2/(2\omega_1)=-(\lambda_\infty(u_P)-\lambda_\infty(u_0))+\frac{\pi\sqrt3}9\pi_h^2$,
and \eqref{eq:watts} becomes (W3), as $1-\pi_h(r)=\pi_h(1/r)$. The value $\lambda_\infty(Q_0)$ follows from the
duplication formula $\lambda(2P)=4\lambda(P)-\log|2y(P)|+\frac14\log|\Delta|$, which the displayed $\lambda_\infty$
satisfies by $\sigma(2u)=-\wp'(u)\sigma(u)^4$ and $\wp'=2y$, applied at $Q_0$, where $2Q_0=-Q_0$ and
$\lambda_\infty(-P)=\lambda_\infty(P)$. The identity (W3) holds
for the displayed function $\lambda_\infty$ whatever it is called. That it is the N\'eron local height follows from the
uniqueness in \cite[Thm.~VI.1.1]{Sil94} (over $K=\RR$): it is continuous on $E(\RR)\setminus\{O\}$ (so bounded away
from $O$), $\lambda_\infty-\frac12\log|x|$ has a limit at $O$ (namely $-\frac1{12}\log|\Delta|$, as $\sigma(u)\sim u$), and
it satisfies the duplication formula above.
Numerically (W3) holds to $10^{-153}$ at ten values of $r$, and $\lambda_\infty(Q_0)$ to $10^{-115}$
(\texttt{watts\_sigma.gp}, \texttt{sle\_checks.gp}).
\end{proof}

\begin{remark}[why $r\ne1$ is harder; an open problem]\label{rem:watts-quadratic}
By \cite[Prop.~18.3, Thm.~18.6]{HW22}, $2\log\sigma(u)-u\zeta(u)$ is a $1$-period modulo logarithms of algebraic
numbers. So $G$ equals $3u_P\zeta(u_P)$ plus $1$-periods, and $u_P\zeta(u_P)$ contains the product $L\,\zeta(u_P)$ of two
incomplete periods; equivalently (W3) contains $\pi_h^2$. Linear relations among $1$-periods \cite{HW22} say nothing about
such products. At $r=1$ the product collapses ($L=\omega_1/6$, $\zeta(\omega_1/2)=\eta_1/2$, $L\zeta=\pi\sqrt3/6$), which is
why (W1) is elementary; for $r\ne1$ with $r^2\in\QQ$, $P(\lambda(ir))$ has infinite order (Theorem~\ref{thm:main}), so
there is no collapse. This explains the difficulty; it does not rule out another route. \emph{Is $\pi_{hv}(r)$
transcendental for $r^2\in\QQ$, $r\ne1$?} At $120$ digits, PSLQ finds no relation between $X=\frac\pi{\sqrt3}(\pi_{hv}-\pi_h(1-\pi_h))$,
$\pi/\sqrt3$ and $\log$ of $2,3,5,7,1+\sqrt2,2+\sqrt3,\frac{1+\sqrt5}2$ (coefficients $\le10^5$) at
$r=\sqrt2,\sqrt3,2,\sqrt5,\sqrt7,3$, and recovers $4X+4\log2-3\log3=0$ at $r=1$ (\texttt{watts\_falsity.py}).
\end{remark}

%% file: s_annulus.tex
\section{Annulus and torus}\label{sec:annulus}

For $0<r<R$ let $\tau=\frac1{2\pi}\log(R/r)$ be the modulus of $\{r<|z|<R\}$. Let $p_B$ be the scaling limit of the
probability that an open path crosses the annulus, and $p_{BW}$ that of the probability that both an open and a closed
path cross it (site percolation on the triangular lattice). Cardy predicted these formulas (\cite{Car06} for $p_B$,
\cite{Car02} for $p_{BW}$; \cite{Car02} uses a different convention for $p_B$), and Sun, Xu and Zhuang proved
\cite[Thm.~1.1]{SXZ24}, that with the Dedekind eta function
\begin{equation}\label{eq:sxz}
  p_B=\sqrt{\tfrac32}\,\frac{\eta(6i\tau)\,\eta(\frac32i\tau)}{\eta(2i\tau)\,\eta(3i\tau)},\qquad
  p_{BW}=\sqrt3\,\frac{\eta(i\tau)\,\eta(6i\tau)^2}{\eta(3i\tau)\,\eta(2i\tau)^2}.
\end{equation}
As far as we know \cite{SXZ24} (arXiv v2, 2025) is not yet refereed. The results below are proved for the right-hand
sides of \eqref{eq:sxz}, and for the percolation probabilities conditionally on \cite[Thm.~1.1]{SXZ24}.

\begin{theorem}\label{thm:annulus}
(i) If $r/R\in(0,1)$ is algebraic, then $p_B$ and $p_{BW}$ are transcendental.
(ii) If $\tau$ is algebraic, then $p_B$ and $p_{BW}$ are algebraic if $\tau^2\in\QQ$ and transcendental otherwise.
(iii) At $\tau=1$, $p_{BW}=0.35938\ldots$ is a root of the irreducible polynomial $x^8-6x^4+24x^2-3$, and
$p_B=0.63645\ldots$ satisfies $p_B^8=(21-12\sqrt3)/8$.
\end{theorem}

Put $w=i\tau/2$, $f_B(w)=\eta(12w)\eta(3w)/(\eta(4w)\eta(6w))=p_B/\sqrt{3/2}$, and $w'=i\tau$,
$t_W(w')=p_{BW}^4/9=\eta(w')^4\eta(6w')^8/(\eta(3w')^4\eta(2w')^8)=q-4q^2+\cdots$. By Ligozat's criterion \cite{Lig75},
$f_B^{24}$ is a modular function for $\Gamma_0(12)$ (weight $0$; $\sum\delta r_\delta=120$, $\sum(12/\delta)r_\delta=0$;
$\prod\delta^{r_\delta}=(3/2)^{24}$ a square), with orders $0,-3,8,-9,-1,5$ at the cusps $1,\frac12,\frac13,\frac14,\frac16,\frac1{12}$;
and $t_W$ is one for $\Gamma_0(6)$ (data $24$, $0$, $3^4$), with orders $0,-1,0,1$ at $1,\frac12,\frac13,\frac16$.
So $t_W$ is a Hauptmodul for $\Gamma_0(6)$, and
\begin{equation}\label{eq:jt}
  j=\frac{(3t_W+1)^3(243t_W^3-405t_W^2+225t_W+1)^3}{t_W(t_W-1)^2(9t_W-1)^6}:
\end{equation}
both sides are modular functions for $\Gamma_0(6)$ with at most $24$ poles on $X_0(6)$, and their $q$-expansions agree
to $O(q^{59})$ (\texttt{jrel.gp}). Both functions have integer coefficients and no zeros or poles on $\mathbb H$.

\begin{lemma}\label{lem:special}
Let $f$ be a non-constant modular function for $\Gamma_0(N)$, holomorphic on $\mathbb H$, with algebraic
$q$-coefficients, and $z_0\in\mathbb H$. Then $f(z_0)\in\Qbar$ if and only if $j(z_0)\in\Qbar$.
\end{lemma}

\begin{proof}
The elementary symmetric functions of the $f\circ\gamma$, $\gamma\in\Gamma_0(N)\backslash\mathrm{SL}_2(\ZZ)$, are
polynomials in $j$, with algebraic coefficients by the $q$-expansion principle \cite[\S\S6.1--6.2]{Shi71}; this gives
``if''. Conversely, let $P(f,j)=0$ with $P\in\Qbar[X,Y]$ irreducible. If $f(z_0)=\alpha\in\Qbar$ and
$P(\alpha,Y)\equiv0$, then $X-\alpha$ divides $P$ and $f$ is constant; so $P(\alpha,Y)\ne0$ and $j(z_0)\in\Qbar$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:annulus}]
By Lemma~\ref{lem:special} (or \eqref{eq:jt} for $t_W$), $p_B$, resp.\ $p_{BW}$, is algebraic iff $j(w)$, resp.\
$j(w')$, is.
(i) The nomes $(r/R)^{1/2}$ and $r/R$ are algebraic in $(0,1)$, so $j$ is transcendental there by the theorem of
Barr\'e-Sirieix, Diaz, Gramain and Philibert \cite{BDGP96}.
(ii) $w,w'$ are algebraic, and imaginary quadratic iff $\tau^2\in\QQ$. Otherwise $j(w)$, $j(w')$ are transcendental
by Schneider \cite{Sch37}, \cite[Cor.~21]{Wal08}; if $\tau^2\in\QQ$ they are singular moduli.
(iii) The numerator of $R(x^4/9)-1728$, with $R$ the right side of \eqref{eq:jt} and $1728=j(i)$, is the product of the
squares of $x^8-6x^4\pm24x^2-3$ and $x^8-6x^4-3$, and $p_{BW}(1)$ is a root of the first factor only
(\texttt{annulus\_values.gp}). For $p_B$, let $F=f_B^{24}$ and let
$h=\eta(4z)^4\eta(6z)^2/(\eta(2z)^2\eta(12z)^4)=q^{-1}+\cdots$, a Hauptmodul for $\Gamma_0(12)$ (by Ligozat's criterion,
with a simple pole at $\infty$ and a simple zero at the cusp $\frac14$). Then
\[
  F=\frac{(h+1)^8}{(h-1)\,h^9\,(h+3)^3},\qquad j=\frac{P_j(h)}{(h-3)^{12}(h-1)h^3(h+1)^4(h+3)^3},
\]
with $P_j=(h^2+6h-3)^3(h^6+234h^5+747h^4+540h^3-729h^2-486h-243)^3$. Each identity, cleared of denominators, is a
modular function for $\Gamma_0(12)$, holomorphic on $\mathbb H$, with at most $26$, resp.\ $48$, poles, and its
$q$-expansion vanishes to order $>100$; so it vanishes identically. At $w=i/2$, $j(w)=j(2i)=66^3$, so $F(i/2)$ is a root
of $m(X)=\mathrm{Res}_h\bigl(P_j(h)-66^3Q_j(h),\,Q(h)X-P(h)\bigr)$, where $F=P/Q$ and $j=P_j/Q_j$ as displayed. Over
$\QQ$, $m$ has irreducible factors of degrees $2,4,16$, and the quadratic one is the minimal polynomial of
$\alpha=(\frac23)^{12}(\frac{21-12\sqrt3}8)^3$. An Arb ball for $F(i/2)$ excludes the zeros of the other two factors
and the conjugate of $\alpha$ (\texttt{pB\_exact.gp}, \texttt{pB\_certify.py}). Hence $F(i/2)=\alpha$, and since
$p_B(1)=\sqrt{3/2}\,f_B(i/2)>0$, $p_B(1)^{24}=(\frac32)^{12}\alpha=(\frac{21-12\sqrt3}8)^3$ gives
$p_B(1)^8=(21-12\sqrt3)/8$.
\end{proof}
Control: at $\tau^2=d\in\QQ$ the nome $e^{-2\pi\sqrt d}=(-1)^{2i\sqrt d}$ is transcendental (Gelfond--Schneider), so
\cite{BDGP96} does not apply, and the values are indeed algebraic.

\begin{remark}[the torus, conditionally]\label{rem:torus}
Pinson \cite{Pin94} gave physics-level (unproved) formulas for the probability $\pi(H)$ that the homology classes of the
crossing clusters on a torus generate the subgroup $H\subset\ZZ^2$; we use them as restated in
\cite[eqs.~(2)--(7)]{MDSA09}. On a rectangular torus $\tau=iy$, with $q=e^{-2\pi y}$ and $T(c)=\sum_nq^{cn^2}$,
Poisson summation gives (checked numerically, \texttt{torus\_blocks.gp})
\[
  \pi(\{0\})=\frac{T(\frac3{16})T(\frac43)-T(\frac34)T(\frac13)}{2\,\eta(iy)^2},
\]
\[
  \pi(\{(1,0)\})=\frac{\sum_nq^{\frac{(3n-1)^2}{12}}-\sum_nq^{\frac{3(2n-1)^2}{16}}}{\eta(iy)^2}.
\]
Each theta series over $\eta(iy)$ is a modular function of weight $0$. So, if Pinson's formulas hold, the weight-$0$
events ($\{0\}$, $\ZZ^2$ and ``some cluster wraps'') should have algebraic probabilities at every CM modulus
$y^2\in\QQ$, while a single-winding probability such as $\pi(\{(1,0)\})$, of weight $-\frac12$, should be an
algebraic number times $\eta(iy)^{-1}$. Both algebraicity statements are only a proof sketch: Lemma~\ref{lem:special}
covers only modular functions for $\Gamma_0(N)$ without multiplier, and here one needs each block to be a modular
function for a congruence subgroup, up to a character killed by a power, with algebraic $q$-coefficients at every cusp;
we have not written this out.
As $\eta(iy)^{24}\in\Qbar^\times(\omega/\pi)^{12}$ for a period $\omega$ of a CM curve over $\Qbar$, and $\omega/\pi$ is
transcendental (Chudnovsky, \cite[remark after Thm.~29]{Wal08}), such a probability is transcendental at CM moduli
whenever the algebraic factor is nonzero. (\texttt{algdep} at $3000$ digits finds relations of degree $16$--$64$ for
most weight-$0$ blocks at $y=1,\sqrt2,2$, but not all; presumably the remaining ones have degree $>64$. This is not
used.)
\end{remark}

\subsection*{Rectangle, annulus, torus}
The difference is the weight. In the rectangle, $\pi_h$ is an elliptic logarithm over a torsion logarithm, so it is
transcendental at every CM aspect ratio except the square (Theorem~\ref{thm:main}). (The SLE results of
Section~\ref{sec:sle} are of another kind: they hold at rational or algebraic slopes $t$, not at CM aspect ratios.) In
the annulus, $p_B$ and $p_{BW}$ are eta quotients of weight $0$: algebraic exactly at the CM
moduli among algebraic $\tau$, and transcendental at every algebraic radius ratio. On the torus, by Pinson's formulas,
both should occur (Remark~\ref{rem:torus}, a proof sketch): weight-$0$ events are algebraic at CM moduli and
single-winding events, of weight $-\frac12$, are not.

%% file: s7_computation.tex
\section{Computations}\label{sec:computation}

All scripts are in the directory \texttt{anc/} that accompanies this paper, together with their outputs
(\texttt{*.log}, \texttt{*.json}). The PARI scripts use PARI/GP 2.17.3 \cite{PARI}. The Python scripts use
\texttt{mpmath} and call \texttt{gp} where noted. Exact computations certify statements in the proof; numerical ones
only support them.

\begin{center}
\small
\begin{tabular}{@{}p{3.1cm}p{9.0cm}@{}}
\toprule
script & what it computes, and its status \\
\midrule
\texttt{ray\_enum.py} & Proposition~\ref{prop:U4}: the prime-power bound from (C), and the exact enumeration of all
ideals satisfying (E2) and (INV), using integer arithmetic in $\ZZ[\omega]$ modulo ideals. \emph{Exact.} \\
\texttt{torsion\_check.gp} & Table~\ref{tab:finite}: factors $\psi_{12},\psi_{21},\psi_{13}$ over $\QQ$, forms the
$\theta$-polynomials by resultants, and lists the real roots in $(0,\frac14]$ and the degrees. \emph{Exact}, apart
from isolating real roots. \\
\texttt{candidate\_r.py} & Rows 1--5 of Table~\ref{tab:finite}: the column $r$, and the values of $I_\eta$ at the
torsion points ($1/4,2/7,1/7,3/7$). \emph{Numerical}, $50$ digits. (It also lists class number $2$ discriminants; that is not used,
since Lemma~\ref{lem:row2} avoids it.) \\
\texttt{u1\_check.gp} & Remark~\ref{rem:U1check}: exact minimal polynomials of $\theta(ir)$ from class polynomials,
and complete splitting in $R_{-4pq}$ and $R_{-16pq}$ for $16$ pairs $(p,q)$. \emph{Exact}, apart from identifying the
vanishing factor at $200$ digits. Supporting evidence only; the proof is Proposition~\ref{prop:U1}. \\
\texttt{ellcheck.gp} & Proposition~\ref{prop:ellog} (the elliptic-logarithm identity, numerically, to $10^{-78}$), and
Propositions~\ref{prop:examples} and~\ref{prop:relation} (infinite order and the $6$-torsion sum; \emph{exact}, over
number fields). \\
\texttt{gamma0\_check.py} & The identity $\theta(ir)=-16/t((ir-1)/2)$ and \eqref{eq:jtheta}. \emph{Numerical}, $40$
digits. \\
\texttt{cardy\_num.py} & The conventions: $\lambda(ir)$ against Schwarz--Christoffel, hypergeometric formula against
quadrature, symmetry under $r\mapsto1/r$. \emph{Numerical.} \\
\texttt{ref\_e2.gp}, \texttt{ref\_tors.gp} & Independent cross-checks written during review: the (E2) list via ray class groups (\texttt{bnrinit}), and the $\theta$ values of Table~\ref{tab:finite} from lattice points via \texttt{ellztopoint} at $120$ digits, with a scan of all torsion of order $\le40$. \texttt{ref\_tors.gp} is the only source for rows 6--7 of the table
($I_\eta=2/13,5/13$ and their $r$). \emph{Exact} and \emph{numerical}, respectively. \\
\texttt{falsity\_hunt.py}, \texttt{relations\_hunt.py} & The searches for rational values and for two-term rational
relations described in Section~\ref{sec:examples}, over $r\ge1$. \emph{Numerical}: $60$ digits (tolerance
$10^{-40}$) and $45$ digits (tolerance $10^{-35}$, all coprime $|a|,|b|\le3$), respectively. \\
\bottomrule
\end{tabular}
\end{center}

For Sections~\ref{sec:sle} and~\ref{sec:annulus} the scripts are in the subdirectories \texttt{anc/sle/} and
\texttt{anc/annulus/}.

\begin{center}
\small
\begin{tabular}{@{}p{4.7cm}p{7.4cm}@{}}
\toprule
script & what it computes, and its status \\
\midrule
\texttt{sle/schramm\_check.gp} & Section~\ref{sec:sle}: the reductions \eqref{eq:kappa0}, and those for
$P_3$, $P_{12/5}$, $P_{16/5}$, at $120$ digits; controls; the hitting identity. \emph{Numerical.} (The coefficient in
the $\kappa=\frac{12}5$ test is $1$; an earlier copy tested $2$.) \\
\texttt{sle/sle\_checks.gp} & Section~\ref{sec:sle}: the values at $t=\sqrt3$; infinite order of the rational points
in Theorem~\ref{thm:rational-slope} and Proposition~\ref{prop:hit}(iv) at sample $t$, $x$ (\emph{exact}); the
constants $\eta_1\omega_1$, $\zeta(\omega_1/3)$, $\lambda_\infty(Q_0)$ (\emph{numerical}). \\
\texttt{sle/twist\_points.py} & The rational point $(x^2,x^2(2-x))$ of Proposition~\ref{prop:hit}(iv), symbolically
(sympy; the script also checks a point used in an earlier, now superseded proof). \emph{Exact.} \\
\texttt{sle/control\_exact.gp} & The control after Proposition~\ref{prop:hit}: $x^2(1-x)=(2-\sqrt2)^4$ and the order
$4$ of $(x^2,x^2(2-x))$ over $\QQ(\sqrt2)$ at $x=2\sqrt2-2$. \emph{Exact.} \\
\texttt{sle/hit\_vs\_left.gp}, \texttt{sle/torsion\_checks.gp}, \texttt{sle/fk\_pair.gp}, \texttt{sle/genus\_enum.py} &
Proposition~\ref{prop:hit}(ii) numerically; exact orders of sample points; the $4$-torsion sum of
Remark~\ref{rem:sle-controls} (\emph{exact}); a genus table. \\
\texttt{sle/watts\_sigma.gp}, \texttt{sle/watts\_square.py}, \texttt{sle/watts\_falsity.py} & Proposition~\ref{prop:watts}:
(W3) and the $\sigma$-form at $150$ digits, (W1) at $250$ digits, and the relation search. \emph{Numerical.} \\
\texttt{annulus/annulus\_values.gp},\newline \texttt{annulus/jrel.gp}, \texttt{annulus/lig.py} & Section~\ref{sec:annulus}: the
relation \eqref{eq:jt} from $q$-expansions to $O(q^{59})$ (\emph{exact}), Ligozat data and cusp orders, the
factorisation at $\tau=1$ (\emph{exact}, root selected numerically), and $p_B(1)^8$ (\emph{numerical}). \\
\texttt{annulus/pB\_exact.gp},\newline \texttt{annulus/pB\_certify.py} & Theorem~\ref{thm:annulus}(iii) for $p_B$:
$F=f_B^{24}$ and $j$ as rational functions of the Hauptmodul $h$ (verified to $O(q^{100})$), $j(2i)=66^3$ from
$\Phi_2$, the resultant $m(X)$ and its factorisation (\emph{exact}); an Arb enclosure of $F(i/2)$ that excludes every
root of $m$ other than $\alpha$ (\emph{certified}, python-flint). \\
\texttt{annulus/torus\_blocks.gp}, \texttt{annulus/torus\_annulus.py} & Remark~\ref{rem:torus}: Pinson's sums against
the theta forms, and \texttt{algdep} searches. \emph{Numerical.} \\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Acknowledgements}
Independent AI review passes (a gate review of the three riskiest steps, a whole-chain review, and a referee pass on
Sections~\ref{sec:sle} and~\ref{sec:annulus}) checked the argument, the computations and the citations, and their
repairs are incorporated. Any errors are the author's responsibility.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The author directed the project and is responsible for its content.